\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[width=150mm,height=229mm,hcentering,includehead,headsep=6mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Area and Intrinsic Diameter of Closed Convex Surfaces},
  pdfauthor={Tseng},
  pdfsubject={Alexandrov's isodiametric inequality and its equality case},
  pdfkeywords={convex surfaces, intrinsic diameter, rigidity, Green function}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\B}{\overline{B}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\dd}{\mathrm{d}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}

\title[Area and intrinsic diameter of convex surfaces]
  {\large Area and Intrinsic Diameter\\of Closed Convex Surfaces}
\author{Tseng}
\date{}
\thanks{\textit{AI Disclosure:} The author selected the problem. AI developed the proof and wrote the manuscript.}

\begin{document}

\begin{abstract}
We prove that a closed convex surface of area \(A\) and intrinsic
diameter \(D\) satisfies \(A\leq(\pi/2)D^2\), with equality precisely
for the double of a Euclidean disk. The inequality follows from a
two-point maximum argument combining a trace identity for the Green
function on a two-sphere with the second variation of energy.
For rigidity, we study limits of almost maximizing pairs under smooth
approximation. The midpoints of limiting pairs at distance less than
\(D\) are centers of flat disks of radius \(D/2\).
A measure on the limiting pairs singles out two disks with disjoint
interiors, and a Laplacian comparison identifies their boundary
arclengths. A convexity argument then rules out equality on the
boundary of a three-dimensional convex body.
\end{abstract}

\maketitle

\section{Introduction}

Gluing two copies of a Euclidean disk along their boundaries doubles the
area and preserves the diameter. Alexandrov's isodiametric problem asks
whether this construction gives the greatest possible area of a closed
convex surface of prescribed intrinsic diameter, and whether it is the
only extremizer \cite{Alexandrov,Shioya}.

A \emph{convex body} in \(\R^n\) is a compact convex set with nonempty
interior. By a \emph{closed convex surface} we mean either the boundary
of a convex body in \(\R^3\) or the double of a planar convex body,
formed by identifying the two copies of each boundary point. The
distance \(d\) is the intrinsic length metric, and
\(D=\sup_{x,y\in M}d(x,y)\). The area \(A\) is the Euclidean
two-dimensional Hausdorff measure of the boundary in the first case
and the sum of the two planar areas in the second.

\begin{theorem}\label{thm:main}
Every closed convex surface \(M\) satisfies
\begin{equation}\label{eq:main}
  A\leq\frac{\pi}{2}D^2.
\end{equation}
Equality holds if and only if \(M\) is the double of a Euclidean disk
of radius \(D/2\). In particular, the inequality is strict on the
boundary of every convex body in \(\R^3\). The constant is optimal
even among smooth strictly convex surfaces.
\end{theorem}

For smooth two-spheres of nonnegative Gaussian curvature, Calabi and Cao
\cite{CalabiCao} obtained \(A/D^2\leq8/\pi\), and Shioya
\cite[Corollary~2]{Shioya} improved the upper bound to
\((\sqrt{21}-3)\pi/2\). Freitas and Krej\v{c}i\v{r}\'{\i}k
\cite{FreitasKrejcirik} proved the conjectured bound for ellipsoids
using the cut locus of an umbilical point. Stehl\'{\i}k
\cite[Theorem~1]{Stehlik} obtained \(A/D^2\leq2\pi/3\) for general
closed convex surfaces by averaging over the curvature measure.

\subsection*{Outline of the proof}
On a smooth sphere we vary the endpoints of a minimizing geodesic
with opposite unit velocities, identifying their tangent planes by
parallel transport. Summed over two orthogonal directions, the second
derivatives of a logarithmic Green function \(G\) give \(-4\pi/A\).
The corresponding sum for suitable smooth lower supports of
\(\tfrac12 d^2-a\log d\) is at least \(8\) when \(a>D^2\). Adding
\(bG\) with \(b>a\) forces the maximum off the diagonal. Comparison
at that maximum gives \(8\leq4\pi b/A\), and we let \(b\downarrow D^2\).

Smooth approximation transfers the bound to arbitrary convex bodies.
Strictness requires a separate argument, since the ratios for smooth
surfaces can converge to the sharp constant. Suppose a convex boundary
attains equality and scale it to diameter one. Sections~\ref{sec:limit}
and~\ref{sec:distance} put the approximations in common conformal
coordinates and retain the error in Laplacian comparison as a measure.
In Section~\ref{sec:midpoint}, a perturbation at a midpoint forces
this measure, weighted by the squared distance, to vanish in a ball
of radius \(1/2\).

Each such ball is a flat disk. An analytic argument in
Section~\ref{sec:finite} shows that there are only finitely many
possible centers. A second perturbation gives a probability measure
on limiting maximizing pairs with prescribed first marginal and
distance distribution. The induced densities on the disks are harmonic.
Unique continuation then forces the disks carrying positive mass to
have disjoint interiors, so there are exactly two. Finally, we compare
the boundary fluxes of squared distance on the two disks. The resulting
arclength identification would force two distinct chords to coincide
in \(\R^3\), a contradiction.

\section{The inequality on a smooth two-sphere}\label{sec:smooth}

Let \((M,g)\) be a smooth oriented Riemannian two-sphere of area \(A\).
We use \(\Delta=\operatorname{div}\nabla\) and let \(J\) denote rotation
by \(\pi/2\) in the positive direction. Hessians on \(M\times M\) are taken with respect
to the product metric.

\begin{lemma}\label{lem:green}
There is a symmetric function \(G\), smooth off the diagonal, with
\(\Delta_xG=\Delta_yG=-2\pi/A\) there and
\begin{equation}\label{eq:log}
 G(x,y)=\log d(x,y)+O(1)\qquad\text{uniformly as }d(x,y)\to0.
\end{equation}
For every orientation-preserving linear isometry \(P:T_xM\to T_yM\),
\(x\ne y\), and positive orthonormal basis \((e_1,e_2)\) of \(T_xM\),
\begin{equation}\label{eq:trace}
 \sum_{i=1}^2\nabla^2G\bigl((e_i,-Pe_i),(e_i,-Pe_i)\bigr)
 =-\frac{4\pi}{A}.
\end{equation}
\end{lemma}

\begin{proof}
By uniformization, identify \(M\) conformally with the unit sphere
\(S\subset\R^3\) so that \(g=e^{2u}g_0\), where \(g_0\) is the round
metric. Put \(L(x,y)=\log|x-y|\), where \(|x-y|\) is the chord length.
In a common oriented stereographic chart, with coordinates \(z,w\)
for \(x,y\), respectively,
\begin{equation}\label{eq:stereo}
 L=\log 2+\log|z-w|-\tfrac12\log(1+|z|^2)-\tfrac12\log(1+|w|^2).
\end{equation}
Since \(g_0=4|dz|^2/(1+|z|^2)^2\) and the planar Laplacian of
\(\log(1+|z|^2)\) is \(4/(1+|z|^2)^2\), the distributional identity is
\[
 (\Delta_{0,x}L)\,\dd\omega=2\pi\delta_y-\tfrac12\,\dd\omega ,
\]
where \(\Delta_0\) and \(\dd\omega\) refer to \(g_0\). Define
\begin{equation}\label{eq:normalization}
 h(x)=-\frac1A\int_S L(x,y)\,\dd A_g(y),\qquad
 G(x,y)=L(x,y)+h(x)+h(y).
\end{equation}
Then \(\Delta_0 h=\tfrac12-(2\pi/A)e^{2u}\), so \(h\) is smooth by
elliptic regularity. The identity \(\Delta_g=e^{-2u}\Delta_0\) yields
the asserted Laplacians. The chord length and the round distance are
uniformly comparable, as are the round distance and \(d\). This proves
the asymptotic formula in \eqref{eq:log}.

Write \(H(X,Y)=\nabla^2 G((X,0),(0,Y))\). The product connection
has no mixed terms. Only \(\log|z-w|\) in \eqref{eq:stereo} contributes,
so
\[
 H(X,Y)=\operatorname{Re}\frac{dz(X)\,dw(Y)}{(z-w)^2},
 \qquad H(JX,JY)=-H(X,Y).
\]
Indeed, \(dz(JX)=i\,dz(X)\) and \(dw(JY)=i\,dw(Y)\).
Since \(e_2=Je_1\) and \(PJ=JP\), the mixed terms cancel. The left
side of \eqref{eq:trace} is therefore
\[
 \Delta_xG+\Delta_yG-2\sum_{i=1}^2H(e_i,Pe_i)=-\frac{4\pi}{A}.
 \qedhere
\]
\end{proof}

\subsection*{Distance comparison along endpoint variations}
Suppose now that \(K\geq0\). For \(x\ne y\), let \(r=d(x,y)\) and
let \(\gamma:[0,1]\to M\) be any minimizing geodesic from \(x\)
to \(y\) of speed \(r\). Write \(P_s\) for parallel transport from
\(x\) to \(\gamma(s)\), and put
\[
 P=P_1,\qquad e_1=\dot\gamma(0)/r,\qquad e_2=Je_1.
\]
The endpoint curves are \(x_i(t)=\exp_x(te_i)\) and
\(y_i(t)=\exp_y(-tPe_i)\). A smooth lower support along such a curve
means a smooth function of \(t\) lying below the given function near
zero, with equality at zero.

\begin{lemma}\label{lem:variation}
Let \(v=r^2/2\) and let \(f\) be smooth and decreasing near \(v\).
Along the two endpoint curves the functions
\(f(d(x_i(t),y_i(t))^2/2)\) admit smooth lower supports \(B_i\) with
\begin{equation}\label{eq:radial}
 \sum_{i=1}^2 B_i''(0)\geq 8 f'(v)+4r^2 f''(v).
\end{equation}
For fixed \(m\), the function \(d(m,\cdot)^2\) has smooth upper
supports along any orthonormal pair of geodesic directions whose
second derivatives sum to at most \(4\).
\end{lemma}

\begin{proof}
Consider
\[
 \Gamma_i(s,t)=\exp_{\gamma(s)}\bigl(t(1-2s)P_se_i\bigr),\qquad
 E_i(t)=\frac12\int_0^1|\partial_s\Gamma_i(s,t)|^2\,\dd s.
\]
By Cauchy--Schwarz,
\[
 \tfrac12d(x_i(t),y_i(t))^2\leq E_i(t),\qquad E_i(0)=v.
\]
For small \(|t|\) both quantities lie in the interval of monotonicity.
Thus \(B_i(t)=f(E_i(t))\) is a lower support. This comparison remains
valid at cut points, including conjugate endpoints. For a related
two-point comparison see Andrews and Clutterbuck
\cite[Section~2]{AndrewsClutterbuck}.

The variational fields are \(V_i=(1-2s)P_se_i\), so
\(\nabla_s V_i=-2P_se_i\). Since \(\dot\gamma=rP_se_1\),
\[
 E_i'(0)=\int_0^1\langle\nabla_sV_i,\dot\gamma\rangle\,\dd s
 =-2r\langle e_i,e_1\rangle,\qquad
 \sum_{i=1}^2\bigl(E_i'(0)\bigr)^2=4r^2.
\]
The curves in the \(t\)-direction are geodesics, hence the endpoint
acceleration terms in the second variation vanish. We obtain
\[
 E_i''(0)=\int_0^1\!\left(
 |\nabla_s V_i|^2-K(\gamma(s))
 \bigl(r^2|V_i|^2-\langle V_i,\dot\gamma\rangle^2\bigr)
 \right)\dd s.
\]
Only \(V_2\) contributes to the curvature term. Consequently
\[
 \sum_{i=1}^2 E_i''(0)
 =8-r^2\int_0^1(1-2s)^2K(\gamma(s))\,\dd s\leq8.
\]
The chain rule and \(f'(v)\leq0\) give \eqref{eq:radial}.

With one endpoint fixed at \(m\), use instead the fields \(sP_se_i\)
along a minimizer starting at \(m\), choosing the basis by transport
back from the moving endpoint. Twice the energy is now an upper
support and its second derivative is at most \(2\) in each direction.
At \(m\) the squared distance itself is smooth with Hessian \(2g\).
\end{proof}

\begin{proposition}\label{prop:smooth}
A smooth Riemannian two-sphere of nonnegative Gaussian curvature,
area \(A\) and diameter \(D\) satisfies \eqref{eq:main}.
\end{proposition}

\begin{proof}
For \(D^2<a<b\) define, off the diagonal,
\[
 F(x,y)=\tfrac12d(x,y)^2-a\log d(x,y)+bG(x,y).
\]
By \eqref{eq:log}, \(F=(b-a)\log d+O(1)\) tends uniformly to
\(-\infty\) at the diagonal. Compactness gives a maximizing pair of
distinct points. The distance term is \(f(d^2/2)\), where
\[
 f(v)=v-\frac a2\log(2v),\qquad
 f'(v)=1-\frac{a}{2v},\qquad f'(v)+vf''(v)=1.
\]
The logarithm makes \(f\) decreasing for \(0<v\leq D^2/2\) while
leaving the right side of \eqref{eq:radial} equal to \(8\).
Apply Lemma~\ref{lem:variation} at the maximizing pair. Adding \(bG\)
along the product geodesics gives two smooth lower supports of \(F\),
each with a local maximum at zero. Parallel transport preserves
orientation, so \eqref{eq:trace} implies
\[
 0\geq 8-\frac{4\pi b}{A}.
\]
Thus \(A\leq\pi b/2\). For every \(b>D^2\) we can choose \(a\) between
\(D^2\) and \(b\). Letting \(b\downarrow D^2\) gives the result.
\end{proof}

\section{Approximation and the conformal limit}\label{sec:limit}

\subsection{Monotonicity and approximation}
If \(C_1\subseteq C_2\) are convex bodies in \(\R^3\), then
\begin{equation}\label{eq:inclusion}
 A(\partial C_1)\leq A(\partial C_2),\qquad
 D(\partial C_1)\leq D(\partial C_2).
\end{equation}
Indeed, the nearest-point projection \(\Pi\) onto \(C_1\) is
\(1\)-Lipschitz in the ambient Euclidean metric. The characterization
\(\Pi(y)=x\) for \(x\in C_1\) is
\(\langle y-x,z-x\rangle\leq0\) for every \(z\in C_1\).
Applying it twice gives
\[
 |\Pi(y)-\Pi(y')|^2\leq\langle y-y',\Pi(y)-\Pi(y')\rangle.
\]
No point of \(\partial C_2\) lies inside \(C_1\), so \(\Pi\) maps
\(\partial C_2\) into \(\partial C_1\). For \(x\in\partial C_1\)
take any outward supporting unit normal \(n\). The last point
\(y=x+tn\) of this ray in \(C_2\), possibly with \(t=0\), projects
to \(x\). Thus the restriction is onto. It increases neither
two-dimensional Hausdorff measure nor the length of any rectifiable
curve, proving both assertions.

Translate a given convex body \(C\) so that
\(r_0\B\subset C\subset R_0\B\), where \(r_0>0\) and \(\B\) is the
closed unit ball. Let \(\delta_C\) be the Euclidean distance to \(C\)
and let \(\eta_\varepsilon\) be a nonnegative smooth mollifier of
integral one supported in \(\varepsilon\B\). Put
\[
 u_\varepsilon(x)=(\delta_C*\eta_\varepsilon)(x)+\varepsilon|x|^2,
 \qquad C^\varepsilon=\{u_\varepsilon\leq\varepsilon(2+R_0^2)\}.
\]
Convexity and the Lipschitz bound for \(\delta_C\) give
\[
 \nabla^2 u_\varepsilon\geq 2\varepsilon\,\mathrm{Id},
 \qquad |\delta_C*\eta_\varepsilon-\delta_C|\leq\varepsilon.
\]
On \(C\) we have \(u_\varepsilon\leq\varepsilon(1+R_0^2)\).
The defining level is above the minimum of a coercive strictly convex
function and hence is compact and regular. Its second fundamental
form with the outward normal is the tangential restriction of
\(\nabla^2u_\varepsilon/|\nabla u_\varepsilon|\), with the convention
\(\mathrm{II}(X,X)=\langle D_X n,X\rangle\). The boundary is a smooth
sphere of positive Gaussian curvature. Moreover,
\begin{equation}\label{eq:sandwich}
 C\subset C^\varepsilon
 \subset C+\varepsilon(3+R_0^2)\B
 \subset (1+c_0\varepsilon)C,\qquad c_0=\frac{3+R_0^2}{r_0}.
\end{equation}
Here the last inclusion uses \(C+\lambda C=(1+\lambda)C\) for
\(\lambda\geq0\). By \eqref{eq:inclusion}, areas and intrinsic diameters
converge to those of \(\partial C\). Applying
Proposition~\ref{prop:smooth} to \(\partial C^\varepsilon\) and taking
the limit proves \eqref{eq:main} for \(\partial C\).

\subsection{A common parametrization}
For the rigidity argument suppose, toward a contradiction, that
\(\partial C\) attains equality. After scaling we have
\begin{equation}\label{eq:equality}
 D=1,\qquad A=\frac{\pi}{2}.
\end{equation}
Rescale a sequence of the preceding approximations about the origin to
obtain smooth positively curved boundaries \(M_j=\partial C_j\) with
\(D_j=1\), \(A_j\to A\). By \eqref{eq:sandwich},
\[
 (1-\varepsilon_j)C\subset C_j\subset(1+\varepsilon_j)C,
 \qquad \varepsilon_j\downarrow0.
\]
Pass to subsequences as needed, keeping the index \(j\).

Let \(R_j:S\to M_j\) and \(R:S\to\partial C\) be the radial
parametrizations. They are uniformly bi-Lipschitz for the round and
intrinsic distances. In fact, a common inner ball of radius \(a>0\)
bounds the Lipschitz constant of the gauges
\(p_j(x)=\inf\{\lambda>0:x\in\lambda C_j\}\) by \(1/a\), by
subadditivity. A common outer ball bounds these gauges away from zero
on \(S\). Thus \(R_j(x)=x/p_j(x)\) is uniformly Lipschitz, also for
intrinsic distances by mapping round arcs. The inverses are restrictions
of the uniformly Lipschitz radial projection on \(\{|x|\geq a\}\).
The same estimates apply to \(R\) and to the two dilates of \(R\).

The inclusions give \(R_j=R+O(\varepsilon_j)\) uniformly. They also
give uniform convergence of the pulled-back distances. Indeed, project
\((1+\varepsilon_j)\partial C\) onto \(M_j\) by nearest points.
The image of \((1+\varepsilon_j)R(x)\) is within \(O(\varepsilon_j)\)
of \(R_j(x)\) first in Euclidean and then in intrinsic distance, by the
uniform radial bounds. Projecting curves gives the upper comparison.
Projecting \(M_j\) onto \((1-\varepsilon_j)\partial C\) gives the
lower comparison with the same order of error.

Choose orientation-preserving conformal parametrizations
\(X_j:S\to M_j\) and precompose with M\"obius transformations so that
\(R_j^{-1}X_j\) fixes three prescribed distinct points of \(S\).
The radial bounds imply that these self-maps are uniformly
quasiconformal. The compactness theorem for normalized quasiconformal
maps \cite[Section~3.1]{Martin} gives uniform convergence along a
subsequence, also for the inverses, to mutually inverse homeomorphisms.
It follows that \(X_j\to X:S\to\partial C\) uniformly, with \(X\) a
homeomorphism. Write
\[
 g_j=X_j^*g_{M_j}=\rho_j^2g_0,\quad u_j=\log\rho_j,\quad
 \dd\alpha_j=\rho_j^2\,\dd\omega,\quad \dd\kappa_j=K_j\,\dd\alpha_j.
\]
Let \(d_j\) be the distance of \(g_j\) and \(d\) the intrinsic distance
of \(\partial C\) pulled back by \(X\). The radial comparison implies
\begin{equation}\label{eq:uniform}
 d_j\longrightarrow d\qquad\text{uniformly on }S\times S .
\end{equation}
In particular \(d\) induces the given topology and is a geodesic
metric, as is also seen by passing to limits of constant-speed
minimizers. Balls without a subscript will refer to \(d\).

\subsection{Compactness of the area densities}
By Gauss--Bonnet the nonnegative measures \(\kappa_j\) have mass
\(4\pi\). Pass to a weak limit \(\kappa\). Write \(d_0\) for round
distance and set \(\D f=(\Delta_0 f)\,\dd\omega\) in the distributional
sense. In any conformal chart this is the planar distributional
Laplacian with respect to coordinate area. The curvature equation
\(-\D u_j=\kappa_j-\dd\omega\) and the formula for \(L\) give
\begin{equation}\label{eq:potential}
 u_j(x)=c_j+\frac1{2\pi}\int_S\log\frac2{|x-y|}\,\dd\kappa_j(y)
\end{equation}
for constants \(c_j\).

\begin{lemma}\label{lem:density}
After passage to a subsequence, for some \(p>1\) we have
\begin{equation}\label{eq:densities}
 u_j\longrightarrow u\text{ in }L^1(S),\qquad
 \rho_j^2\longrightarrow \rho^2=e^{2u}\text{ in }L^p(S,\dd\omega).
\end{equation}
There is a constant \(c>0\) with
\begin{equation}\label{eq:lower}
 \rho_j\geq c,\qquad \rho\geq c,\qquad d_j\geq c\,d_0,\qquad d\geq c\,d_0.
\end{equation}
For the pointwise representative of \(u\) given by the limiting
potential in \eqref{eq:potential}, we have
\(\liminf_j u_j(x_j)\geq u(x)\) whenever \(x_j\to x\).
\end{lemma}

\begin{proof}
The kernel in \eqref{eq:potential} is nonnegative, so the bounded
areas give an upper bound on \(c_j\). Suppose
\(U\Subset V\) are open and \(\kappa(\overline V)<2\pi\).
For large \(j\), \(m_j=\kappa_j(V)/(2\pi)\leq m<1\).
The part of the potential from \(S\setminus V\) is bounded on \(U\).
Choose \(p_0>1\) with \(p_0m<1\). Jensen's inequality applied to
\(\kappa_j|_V/\kappa_j(V)\) bounds the exponential of \(2p_0\)
times the remaining potential by the average of
\((2/|x-y|)^{2p_0m}\). The zero-mass case is immediate.
This kernel is integrable in \(x\) uniformly in \(y\), hence
\begin{equation}\label{eq:jensen}
 \sup_j\int_U e^{2p_0(u_j-c_j)}\,\dd\omega<\infty.
\end{equation}

First choose one nonempty such \(U\) around a nonatomic point of
\(\kappa\). By \eqref{eq:uniform}, \(U\) contains a \(d_j\)-ball of
fixed radius \(\delta>0\) for all large \(j\). Bishop--Gromov comparison
with radius \(1+\epsilon\), followed by \(\epsilon\downarrow0\), gives
\(\alpha_j(U)\geq A_j\delta^2\). Together with \eqref{eq:jensen}
this bounds \(c_j\) below. We may thus assume \(c_j\to c_*\).

Truncating the logarithmic kernel from above gives continuous kernels
whose potentials converge uniformly by weak convergence and compactness.
The tails have \(L^1(\dd\omega)\) norms tending to zero uniformly in
the pole. This proves \(L^1\) convergence to
\[
 u(x)=c_*+\frac1{2\pi}\int_S\log\frac2{|x-y|}\,\dd\kappa(y).
\]
The same truncations give the asserted lower limit at moving points,
and the lower bound for \(c_j\) gives \eqref{eq:lower}.
Passing to almost everywhere convergence, Fatou's lemma gives
\(\int_S e^{2u}\,\dd\omega<\infty\). An atom of \(\kappa\) of mass
at least \(2\pi\) at \(y\) would force \(e^{2u}\geq c'|x-y|^{-2}\),
which is impossible. Thus a finite cover by sets as in
\eqref{eq:jensen} gives a global bound for \(\rho_j^2\) in some
\(L^{p_0}\), \(p_0>1\). Uniform integrability gives strong convergence
in \(L^p\) for \(1<p<p_0\).
\end{proof}

Put \(\dd\alpha=\rho^2\,\dd\omega\). In particular, \(\alpha\) has
full support, \(\alpha(S)=\pi/2\), and \(-\D u=\kappa-\dd\omega\).

\begin{lemma}\label{lem:local}
For every \(m\in S\) the function \(r_m=d(m,\cdot)\) is in \(W^{1,2}(S)\)
and satisfies \(|\nabla_0r_m|\leq\rho\) almost everywhere.
On any open set where \(\rho^2\) agrees almost everywhere with a
smooth positive function, \(d\) is locally the distance of the smooth
metric \(g=\rho^2g_0\). On such a set \(\kappa=K_g\,\dd\alpha\).
\end{lemma}

\begin{proof}
The distance functions \(d_j(m,\cdot)\) converge uniformly and satisfy
\(|\nabla_0 d_j(m,\cdot)|=\rho_j\) almost everywhere. Weak compactness
in \(W^{1,2}\) and lower semicontinuity of the Dirichlet integral
against each nonnegative smooth weight give the gradient bound by
\eqref{eq:densities}.

On the specified open set, \(u\) has a smooth representative.
The distributional curvature equation then gives \(\kappa=K_g\,\dd\alpha\).
The potential representative agrees everywhere with the smooth one,
since the local smooth density gives a continuous logarithmic
potential and the contribution from outside a larger neighborhood
is smooth. The lower limit in Lemma~\ref{lem:density} now implies
\(\rho_j\geq\rho-o(1)\) uniformly on compact subsets.

In a relatively compact convex normal neighborhood for \(g\), the
gradient bound makes each continuous \(r_m\) locally \(1\)-Lipschitz
for \(g\), by the local Sobolev gradient criterion. Integrating this
bound along short geodesics gives \(d\leq d_g\) locally.
For the reverse comparison, take both endpoints sufficiently close to
the center of the neighborhood. By \eqref{eq:lower}, any curve leaving
it has length bounded below by a fixed positive number for all \(g_j\).
By \eqref{eq:uniform} and continuity of \(d\), the minimizing \(g_j\)
curves stay in the neighborhood for large \(j\). Comparing their
lengths by the uniform lower bound for \(\rho_j\) on its closure
gives \(d\geq d_g\) locally.
\end{proof}

\section{Laplacians of distance functions}\label{sec:distance}

Two identities will keep track of both curvature and the cut locus
under the convergence in Section~\ref{sec:limit}.

\begin{lemma}\label{lem:distance}
For each \(m\in S\) there is a nonnegative finite measure \(P_m\)
such that, in distributions,
\begin{equation}\label{eq:distance}
 \D\log r_m=2\pi\delta_m-P_m,\qquad
 \D r_m^2=4\,\dd\alpha-2r_m^2 P_m.
\end{equation}
Its mass and second moment are
\begin{equation}\label{eq:moments}
 P_m(S)=2\pi,\qquad \int_S r_m^2\,\dd P_m=\pi.
\end{equation}
\end{lemma}

\begin{proof}
First fix \(j\) and write \(r=d_j(m,\cdot)\). Use geodesic polar
coordinates \((r,\theta)\) about \(m\) up to the cut time
\(\ell(\theta)\). The area element is \(J(r,\theta)\,\dd r\,\dd\theta\),
where \(J_{rr}+K_jJ=0\), \(J(0,\theta)=0\) and \(J_r(0,\theta)=1\).
Thus \(q=J/r\) decreases weakly from \(1\), by concavity of \(J\)
before the cut time.

Let \(P_{m,j}\) be the pushforward under the polar exponential map
of the nonnegative measure
\[
 -\partial_r q\,\dd r\,\dd\theta
 \quad(0<r<\ell(\theta)),\qquad
 q(\ell(\theta),\theta)\,\dd\theta
 \quad(r=\ell(\theta)),
\]
using the one-sided value at the endpoint. For a smooth test function
\(\varphi\), the weak Laplacian of \(\log r\) paired with \(\varphi\)
is
\[
 -\int_0^{2\pi}\!\int_0^{\ell(\theta)}
       q(r,\theta)\,\partial_r\varphi(r,\theta)\,\dd r\,\dd\theta
 =2\pi\varphi(m)-\int_S\varphi\,\dd P_{m,j}.
\]
Here the cut locus has zero area, and the gradient of \(\log r\)
is locally integrable at the pole. For \(r^2\) the corresponding
factor is \(2rJ=2r^2q\). Integration by parts gives
\(4\,\dd\alpha_j-2r^2P_{m,j}\), including the endpoint term.
Conformal invariance of the Dirichlet integral identifies both weak
Laplacians with \(\D\).

In particular \(P_{m,j}(S)=2\pi\). Take a weakly convergent subsequence.
Since \(c\,d_0(m,\cdot)\leq r\leq1\), uniform distance convergence
also gives convergence of the logarithms in \(L^1(\dd\omega)\).
Together with \eqref{eq:densities} this yields \eqref{eq:distance}.
The first identity determines the weak limit uniquely. Testing both
identities against \(1\) gives \eqref{eq:moments}, since
\(2\alpha(S)=\pi\).
\end{proof}

Define the nonnegative measure
\begin{equation}\label{eq:mu}
 \mu_m=4\,\dd\alpha-\D r_m^2=2r_m^2 P_m.
\end{equation}
We will show that it vanishes near the midpoint of every limiting
maximizing pair of distance less than one.

\section{Maximizing pairs and their midpoints}\label{sec:midpoint}

\subsection{Passage to the limit}
Use \eqref{eq:normalization} on \(S\) with \(\alpha_j,A_j\) to define
\(h_j,G_j\), and with \(\alpha,A\) to define \(h,G\). Since
\(\|L(x,\cdot)\|_{L^{p/(p-1)}(\dd\omega)}\) is uniformly bounded,
\eqref{eq:densities} implies \(h_j\to h\) uniformly. On any smooth
region identified in Lemma~\ref{lem:local}, \(h\) is smooth by
\(\Delta_0 h=\tfrac12-(2\pi/A)\rho^2\). In particular, off the
diagonal in these regions,
\begin{equation}\label{eq:greenlimit}
 G(x,y)=L(x,y)+h(x)+h(y),\qquad
 \Delta_{g,x}G=\Delta_{g,y}G=-\frac{2\pi}{A}=-4.
\end{equation}
The mixed derivative cancellation in Lemma~\ref{lem:green} holds
there as well.

Choose \(1<a_j<b_j\) with \(a_j,b_j\to1\) and put
\begin{equation}\label{eq:Fj}
 F_j=\tfrac12d_j^2-a_j\log d_j+b_jG_j,\qquad
 \sigma_j=\max_{x\ne y}F_j(x,y).
\end{equation}
Each maximum exists by the smooth argument. The maxima are bounded
above, since
\[
 -a_j\log d_j+b_j L
 =a_j\log\frac{|x-y|}{d_j(x,y)}+(b_j-a_j)\log|x-y|
\]
is bounded above by \eqref{eq:lower}. Evaluation at a fixed distinct
pair bounds them below. Pass to a subsequence with \(\sigma_j\to\sigma\).

Let \(\mathcal C\subset S\times S\) consist of the limits of sequences
\begin{equation}\label{eq:near}
 (x_k,y_k)\to(x,y),\qquad j_k\uparrow\infty,\qquad x_k\ne y_k,
 \qquad \sigma_{j_k}-F_{j_k}(x_k,y_k)\to0.
\end{equation}
This set is nonempty and compact by a diagonal selection. It may
contain diagonal pairs. Off the diagonal, local uniform convergence
gives
\begin{equation}\label{eq:limitF}
 F=\tfrac12d^2-\log d+G\leq\sigma,\qquad
 (x,y)\in\mathcal C\ \Longleftrightarrow\ F(x,y)=\sigma .
\end{equation}
The lower bound on the sum of second derivatives of supports for
\(F_j\), along the variations of Lemma~\ref{lem:variation}, is
\[
 \lambda_j=8-\frac{4\pi b_j}{A_j}\longrightarrow0.
\]

\subsection{The midpoint perturbation}
The following lemma converts near equality of the two-point variation
bound into a local equality for the Laplacian of squared distance.

\begin{lemma}\label{lem:midpoint}
Let \((p,q)\in\mathcal C\) with \(d(p,q)<1\). Let \(m\) be any
midpoint of a minimizing path from \(p\) to \(q\), taking \(m=p\)
if \(p=q\). Then \(\mu_m\) vanishes on \(B(m,1/2)\).
For every \(x\) in that ball there exists \(y\in S\) such that
\begin{equation}\label{eq:mid}
 (x,y)\in\mathcal C,\qquad d(m,x)=d(m,y)=\tfrac12d(x,y).
\end{equation}
In particular \((m,m)\in\mathcal C\).
\end{lemma}

\begin{proof}
Take a subsequence and pairs \((p_j,q_j)\) realizing
\eqref{eq:near} for \((p,q)\). For variable \(x,y\) write
\(r=d_j(x,y)\), \(l_x=d_j(m,x)\), \(l_y=d_j(m,y)\) and put
\[
 N_j(x,y)=\frac{r^2}{4}-\frac{l_x^2+l_y^2}{2}.
\]
The inequalities \(r\leq l_x+l_y\) and
\((l_x+l_y)^2\leq2(l_x^2+l_y^2)\) give \(N_j\leq0\).
Moreover \(N_j(p_j,q_j)\to0\).

\medskip
\noindent\emph{Localization.}
Choose a connected smooth domain \(\Omega\) and positive numbers
\(b,R\) with
\[
 p\in\Omega,\qquad \overline\Omega\subset B(m,b),\qquad
 2b<R<1.
\]
We may include in \(\Omega\) any prescribed compact subset of
\(B(m,1/2)\), choosing \(b\) sufficiently close to \(1/2\). Indeed,
the balls are path connected, and one can take a smooth relatively
compact neighborhood of a connected compact set joining a finite
cover of the prescribed set to \(p\) inside the ball.

Suppose \(v_j\) are continuous on \(\overline\Omega\), vanish on
\(\partial\Omega\), and converge uniformly to \(v\) with \(v(p)>0\).
For small \(\eta,\epsilon>0\) set
\begin{equation}\label{eq:localize}
 Z_j=N_j+\eta v_j(x)+\epsilon(r^2-R^2),
 \qquad x\in\overline\Omega,\quad r\leq R .
\end{equation}
On \(x\in\partial\Omega\) we have \(Z_j\leq0\). On \(r=R\),
\(l_y\geq R-l_x\) and \(l_x\leq b+o(1)<R/2\), hence
\(N_j\leq-(R/2-l_x)^2\). Choose \(0<\eta<1/2\) small enough that
\(Z_j\leq0\) there too. Then choose \(\epsilon>0\) so small that
\(Z_j(p_j,q_j)\geq c_1>0\) for all sufficiently large \(j\).
These pairs lie in the interior of the indicated region since
\(d(p,q)=2d(m,p)<2b\).

Choose \(t_j>0\) tending to zero sufficiently slowly that
\begin{equation}\label{eq:scale}
 \sigma_j-F_j(p_j,q_j)+|\lambda_j|=o(t_j).
\end{equation}
The value of \(F_j+t_jZ_j\) at \((p_j,q_j)\) exceeds \(\sigma_j\)
for large \(j\). Since \(F_j\) tends to \(-\infty\) at the diagonal,
the perturbed maximum occurs at an interior pair \((x_j,y_j)\) off
the diagonal. At this pair
\begin{equation}\label{eq:localmax}
 Z_j(x_j,y_j)>0,\qquad 0\leq\sigma_j-F_j(x_j,y_j)=O(t_j).
\end{equation}
In the following two applications the full radial part, in
\(v_0=r^2/2\), is
\[
 f_j(v_0)=v_0-\tfrac{a_j}2\log(2v_0)
            +2t_j(\tfrac14+\epsilon)v_0.
\]
It is decreasing for \(0<r\leq R<1\) when \(j\) is large. Applying
\eqref{eq:radial} to this combined function gives the lower bound
\(8+16t_j(\tfrac14+\epsilon)\).

\medskip
\noindent\emph{Vanishing of the measure.}
If \(\mu_m(B(m,1/2))>0\), choose \(\Omega\) with
\(\mu_m(\Omega)>0\). Solve
\[
 \Delta_0 u_j^*=4\rho_j^2\ \text{ in }\Omega,\qquad
 u_j^*=d_j(m,\cdot)^2\ \text{ on }\partial\Omega,
 \qquad v_j=d_j(m,\cdot)^2-u_j^* .
\]
The functions \(v_j\) converge uniformly on \(\overline\Omega\).
Indeed, harmonic extensions of the boundary data converge uniformly
by the maximum principle. The zero-boundary Poisson solutions
converge in \(W^{2,p}\) by \eqref{eq:densities} and hence uniformly,
since \(p>1\) in dimension two. The limit satisfies
\(-\D v=\mu_m\) in \(\Omega\) with zero boundary values.
By the strong minimum principle for continuous superharmonic
functions, \(v(p)>0\).

In \eqref{eq:localize} the terms besides the radial term and the
constant are
\[
 -(\tfrac12-\eta)l_x^2-\tfrac12l_y^2-\eta u_j^*(x).
\]
Use the upper supports for the squared distances in
Lemma~\ref{lem:variation} with their negative coefficients and
\(\Delta_{g_j}u_j^*=4\). Together with \eqref{eq:trace} the lower
supports at the interior maximum give
\[
 0\geq\lambda_j+t_j
 \bigl[16(\tfrac14+\epsilon)-4(\tfrac12-\eta)-2-4\eta\bigr]
 =\lambda_j+16\epsilon t_j.
\]
This contradicts \eqref{eq:scale} and proves the vanishing assertion.

\medskip
\noindent\emph{Propagation to the whole ball.}
Fix a nonempty open \(U\Subset B(m,1/2)\) and include \(\overline U\)
in \(\Omega\). Take a nonzero \(\xi\in C_c^\infty(U)\), \(\xi\geq0\),
and let \(v_j=v\) solve \(-\Delta_0 v=\xi\) on \(\Omega\) with zero
boundary values. Again \(v(p)>0\). If \(x_j\notin\supp\xi\), then
\(\Delta_{g_j}v(x_j)=0\). Now the two squared distances both have
coefficient \(-1/2\), so the same estimate gives
\(0\geq\lambda_j+16\epsilon t_j\), a contradiction. Hence \(x_j\)
lies in \(\supp\xi\) for all large \(j\).

By \eqref{eq:localmax}, a limiting pair belongs to \(\mathcal C\),
has first entry in \(\overline U\), and satisfies
\[
 \frac{d(x,y)^2}{4}-\frac{d(m,x)^2+d(m,y)^2}{2}
 \geq-\eta\|v\|_\infty .
\]
Let \(\eta\downarrow0\), choosing \(\epsilon\) after \(\eta\) each
time. Compactness gives equality in both inequalities defining the
bound \(N_j\leq0\) in the limit. This is precisely the midpoint
condition in \eqref{eq:mid}. Shrinking \(U\) to an arbitrary prescribed
point of the ball and using compactness once more proves the assertion.
Taking \(x=m\) forces \(y=m\).
\end{proof}

\section{Flat disks about the centers}\label{sec:disk}

Define the compact set of centers
\[
 Z=\{m\in S:(m,m)\in\mathcal C\},\qquad U_m=B(m,1/2)\quad(m\in Z).
\]
Lemma~\ref{lem:midpoint} puts all midpoints of pairs in \(\mathcal C\)
of distance less than one in \(Z\).

\begin{lemma}\label{lem:disk}
For \(m\in Z\) there is an orientation-preserving isometry
\(\iota_m:\{|z|<1/2\}\to U_m\) for the internal length metric of \(U_m\).
It extends to an embedding of the closed disk. Moreover
\(r_m(\iota_m(z))=|z|\) and
\begin{equation}\label{eq:opposites}
 d(\iota_m(z),\iota_m(-z))=2|z|,\qquad
 (\iota_m(z),\iota_m(-z))\in\mathcal C .
\end{equation}
In particular, \(\alpha(U_m)=\pi/4\) and \(\kappa(U_m)=0\).
\end{lemma}

\begin{proof}
Put \(r=r_m\). By Lemma~\ref{lem:midpoint} and \eqref{eq:mu},
\(P_m=0\) on \(U_m\setminus\{m\}\). There \(\log r\) is harmonic
by \eqref{eq:distance}, and \(\D r^2=4\,\dd\alpha\). In particular
\(r\) is smooth off \(m\) in the ball and
\[
 \rho^2=\tfrac14\Delta_0 r^2=|\nabla_0 r|^2
 \qquad\text{almost everywhere}.
\]
The right side is smooth and bounded below by \(c^2\) by continuity
and \eqref{eq:lower}. Lemma~\ref{lem:local} identifies the metric
there.

In a conformal chart centered at \(m\),
\[
 \log r=\beta\log|z|+H(z),\qquad
 \beta=1-\frac{P_m(\{m\})}{2\pi},
\]
with \(H\) harmonic by \eqref{eq:distance}. By \eqref{eq:moments}
and \(r\leq1\), at least \(\pi\) of the mass of \(P_m\) lies off
\(m\), so \(1/2\leq\beta\leq1\). Absorbing \(H\) into a new coordinate
\(\zeta=z\exp((H+i\widetilde H)/\beta)\) using a local harmonic
conjugate \(\widetilde H\), we obtain \(r=|\zeta|^\beta\).
The gradient identity gives the metric
\[
 \beta^2|\zeta|^{2\beta-2}|d\zeta|^2
 =\dd r^2+\beta^2 r^2\,\dd\theta^2,\qquad \theta=\arg\zeta .
\]
If \(\beta<1\), any two points on a sufficiently small circle
\(r=t\) span a shorter angular sector of developed angle at most
\(\pi\beta<\pi\). A straight chord in that sector avoids the vertex
and has length at most \(2t\sin(\pi\beta/2)<2t\). The entire small
closed ball lies in the chart, since \(d\) induces the topology.
This contradicts \eqref{eq:mid}, which supplies two points of that
circle at distance \(2t\). Thus \(\beta=1\), and
Lemma~\ref{lem:local} gives a smooth Euclidean metric at \(m\) as well.

On the punctured ball \(|\nabla_g r|=1\) and
\(\Delta_g r=1/r\). Differentiating the first equation and taking the
trace in dimension two gives
\[
 \nabla_g^2r=\frac1r\bigl(g-\dd r\otimes\dd r\bigr).
\]
Starting at a small Euclidean circle about \(m\), follow the flow of
\(\nabla_g r\). The radius increases at unit speed, and compactness
of the annuli \(0<a\leq r\leq b<1/2\) allows continuation between
any two positive radii below \(1/2\). Backward flow reaches the small
circle from every larger radius. In these coordinates the Hessian
identity gives \(\partial_r g_{\theta\theta}=2g_{\theta\theta}/r\).
The initial Euclidean metric therefore extends as
\(\dd r^2+r^2\dd\theta^2\) throughout \(U_m\).

For \(x=\iota_m(z)\), the minimizing path through \(m\) supplied by
\eqref{eq:mid} lies in \(U_m\), so it is a straight diameter segment
and its other endpoint is \(\iota_m(-z)\). This proves
\eqref{eq:opposites}. Straight segments give
\(d(\iota_m(z),\iota_m(w))\leq|z-w|\), hence a continuous extension
to the closed disk. If distinct boundary points \(z,w\) had the same
image, continuity would give
\[
 1=d(\iota_m(w),\iota_m(-z))\leq|w+z|<1.
\]
The radius separates the boundary from the interior. Thus the extension
is an embedding, and the measure statements follow from
Lemma~\ref{lem:local} and the Euclidean metric.
\end{proof}

\section{Finiteness of the set of centers}\label{sec:finite}

\begin{lemma}\label{lem:finite}
The set \(Z\) is finite.
\end{lemma}

\begin{proof}
If \(Z\) were infinite, compactness would give distinct centers
\(m_n\in Z\setminus\{m\}\) converging to \(m\in Z\).
Use the oriented flat coordinate \(z\) on \(U_m\) from
Lemma~\ref{lem:disk}, with \(z(m)=0\), and write \(a_n=z(m_n)\)
after discarding finitely many terms.
We first show that the accumulation of centers forces a particular
holomorphic parametrization of the entire disk.

\medskip
\noindent\emph{The local holomorphic identity.}
A stereographic coordinate on \(S\) restricts near \(m\) to a
univalent holomorphic function \(f(z)\). In a small disk about \(0\),
\[
 G(z,w)=\log|f(z)-f(w)|-|z|^2-|w|^2
             +\operatorname{Re}\bigl(k(z)+k(w)\bigr)
\]
for a holomorphic function \(k\). Indeed, the stereographic formula for
the chordal distance leaves a sum of two identical one-variable terms
after subtraction of the logarithm. Each has Euclidean Laplacian
\(-2\pi/A=-4\) by \eqref{eq:greenlimit}, so adding the squared modulus
makes it harmonic. The symmetric function
\[
 H(z,w)=\log\frac{f(z)-f(w)}{z-w}+k(z)+k(w)
\]
is holomorphic on the bidisk, since the quotient extends across the
diagonal with value \(f'(z)\), is nowhere zero, and admits a holomorphic
logarithm there. Symmetry of the logarithm follows by continuity from
the diagonal.

The straight segment gives \(d(z,w)\leq |z-w|\). Since
\(r^2/2-\log r\) decreases on \((0,1)\), \eqref{eq:limitF} implies
\begin{equation}\label{eq:holomorphic-bound}
 -\tfrac12|z+w|^2+\operatorname{Re}H(z,w)\leq \sigma ,
\end{equation}
including the diagonal by continuity. For all large \(n\) and all \(z\)
in a fixed smaller disk, \eqref{eq:holomorphic-bound} is an equality
at \(w=2a_n-z\).
Indeed, the segment from \(z\) to \(2a_n-z\) lies in the original
coordinate disk and in \(U_{m_n}\), since each of its points is at
distance at most \(|z-a_n|<1/2\) from \(m_n\). In the flat coordinates
of \(U_{m_n}\) it is again a straight segment with midpoint \(m_n\).
Thus \eqref{eq:opposites} gives both the distance equality and the
maximality of the pair, with the diagonal case following by continuity.

Writing \(s_n=2a_n\), we differentiate at these maxima to obtain
\begin{equation}\label{eq:holomorphic-critical}
 H_z(z,s_n-z)=\overline{s_n}.
\end{equation}
For each small \(z\), the holomorphic function
\(s\mapsto H_z(z,s-z)-H_z(0,s)\) therefore vanishes identically near
zero, by the identity theorem on a disk independent of \(z\).
Thus \(H_z\) depends only on \(s=z+w\). Symmetry gives \(H_w=H_z\),
and hence \(H(z,w)=Q(z+w)\) locally for a holomorphic function \(Q\).

\medskip
\noindent\emph{Determination of the coordinate.}
Put \(\Psi=Q''\) and \(t=z-w\). Taking mixed derivatives gives
\begin{equation}\label{eq:kernel-identity}
 B(z,w):=\frac{f'(z)f'(w)}{(f(z)-f(w))^2}
       =t^{-2}+\Psi(s).
\end{equation}
The definition of \(B\) gives \((\log B)_{zw}=-2B\) off the diagonal,
or \(BB_{zw}-B_zB_w=-2B^3\). Substitution of
\eqref{eq:kernel-identity} yields
\[
 t^{-2}(\Psi''+6\Psi^2)+\Psi\Psi''-(\Psi')^2+2\Psi^3=0.
\]
Since \(s,t\) vary independently, \(\Psi''=-6\Psi^2\) and
\((\Psi')^2=-4\Psi^3\). By \eqref{eq:holomorphic-critical},
\(Q'(s_n)=\overline{s_n}\), so \(Q'(0)=0\) and
\[
 |\Psi(0)|=\lim_{n\to\infty}
 \left|\frac{Q'(s_n)-Q'(0)}{s_n}\right|=1.
\]
Hence a local branch \(b=(-\Psi)^{-1/2}\)
exists at zero and satisfies \((b')^2=1\). It follows that
\(\Psi(s)=-1/(s-c)^2\) for some \(c\) with \(|c|=1\).

The polynomial \(g(z)=(z-c/2)^2\) gives exactly the same kernel
\eqref{eq:kernel-identity} as \(f\). Fixing \(w\) and integrating
in \(z\) gives
\[
 \frac{f'(w)}{f(z)-f(w)}
 =\frac{g'(w)}{g(z)-g(w)}+\text{constant}.
\]
Thus \(f\) is a M\"obius transform of \(g\). This identity extends
meromorphically throughout \(U_m\), since the original stereographic
coordinate is defined on all of \(S\) with values in the Riemann sphere.
Taking \(\zeta=\bar c(c/2-z)\) and changing the spherical coordinate by
a M\"obius transformation gives a global coordinate \(\xi\) with
\begin{equation}\label{eq:square-coordinate}
 \xi=\zeta^2\quad\text{on }U_m,\qquad
 U_m=\{|\zeta-1/2|<1/2\}.
\end{equation}
By the boundary extension in Lemma~\ref{lem:disk}, the point \(v\)
corresponding to \(\zeta=0\) satisfies \(\xi(v)=0\).

\medskip
\noindent\emph{The distance from the boundary point.}
Let \(\beta=1-P_v(\{v\})/(2\pi)\). By \eqref{eq:moments} and
\(r_v\leq1\), we have \(P_v(S\setminus\{v\})\geq\pi\), so
\(\beta\geq1/2\). In the coordinate \(\xi\), \eqref{eq:distance}
gives
\begin{equation}\label{eq:circle-mean}
 \lim_{t\downarrow0}\frac{1}{2\pi\log t}
 \int_{-\pi}^{\pi}\log r_v(te^{i\theta})\,\dd\theta=\beta .
\end{equation}
Indeed, on a coordinate disk of radius \(R<1\), the function
\(\log r_v\) differs from
\[
 \log|\xi|-\frac{1}{2\pi}
    \int_{|u|<R}\log|\xi-u|\,\dd P_v(u)
\]
by a harmonic function in the distributional sense. The circular mean
of the kernel is \(\log\max\{t,|u|\}\). The resulting mean formula
holds first for almost every \(t\) and then by continuity for all
\(0<t<R\). Dividing by \(\log t\) and applying dominated convergence
proves \eqref{eq:circle-mean}.

For \(0<\delta<\pi\) and \(|\theta|\leq\pi-\delta\), the point
\(\zeta=\sqrt t\,e^{i\theta/2}\) belongs to the disk in
\eqref{eq:square-coordinate} for all sufficiently small \(t\).
The triangle inequality gives
\[
 r_v(te^{i\theta})\geq \tfrac12-|\zeta-\tfrac12|
 =\frac{\sqrt t\cos(\theta/2)-t}{1/2+|\zeta-1/2|}
 \geq c_\delta\sqrt t.
\]
On the remaining arc, \eqref{eq:lower} gives \(r_v(te^{i\theta})\geq c' t\)
because \(\xi\) is a regular coordinate at \(v\).
Since \(\log t<0\), \eqref{eq:circle-mean} implies
\(\beta\leq1/2+\delta/(2\pi)\). Letting \(\delta\downarrow0\) yields
\(P_v(\{v\})=\pi\). The remaining mass of \(P_v\) is \(\pi\) and
its second moment is \(\pi\), so it is carried by \(\{r_v=1\}\).

It follows from \eqref{eq:distance} that \(\log r_v\) is harmonic on
\(B(v,1)\setminus\{v\}\). This set contains \(U_m\), since
\(d(v,m)=1/2\). On the simply connected flat disk \(U_m\) write
\(r_v=|q|\) with \(q\) holomorphic. In the coordinate \(\zeta\),
\eqref{eq:distance} gives \(4=\Delta |q|^2=4|q'|^2\), so \(q\) is
affine. Since \(r_v\) tends to zero at \(\zeta=0\), we obtain
\[
 \log r_v=\log|\zeta|=\tfrac12\log|\xi|\qquad\text{on }U_m .
\]
The ball \(B(v,1)\) is connected by minimizing paths from \(v\), and
deleting finitely many points from a connected open surface preserves
connectedness. Hence unique continuation extends the last equality
to \(B(v,1)\setminus\{v,\xi^{-1}(\infty)\}\).

Finally, \(B(v,1)\) is dense. Indeed, on any nonempty open set
where \(r_v=1\), the first identity in \eqref{eq:distance} would
give \(P_v=0\) and the second would then give \(\alpha=0\),
contradicting the full support of \(\alpha\).
Approaching the pole of \(\xi\) within this ball now contradicts
\(r_v\leq1\). Thus \(Z\) has no accumulation point and is finite by
compactness.
\end{proof}

\section{A measure on maximizing pairs}\label{sec:measure}

Write \(Z=\{m_1,\ldots,m_N\}\), using Lemma~\ref{lem:finite}, and set
\(U_i=U_{m_i}\). Let \(\tau_i\) be the half-turn about \(m_i\) in the
Euclidean coordinates of Lemma~\ref{lem:disk}. We first describe the
part of \(\mathcal C\) where \(0<d(x,y)<1\).

\subsection{The local form of the maximizing pairs}
Let \((x,y)\) be such a pair and write \(r=d(x,y)\). By
Lemma~\ref{lem:midpoint}, every minimizing geodesic from \(x\) to \(y\)
has midpoint in \(Z\). If its midpoint is \(m_i\), the whole geodesic
lies in \(U_i\), since its points have distance at most \(r/2\) from
\(m_i\). It is a straight segment in the disk coordinates, so
\(y=\tau_i(x)\).

In fact the geodesic is unique. In coordinates \(z,w\) on \(U_i\),
the smooth function
\[
  \tfrac12|z-w|^2-\log|z-w|+G(z,w)
\]
is bounded above off the diagonal by \(F\), since
\(d(z,w)\leq |z-w|<1\) and the radial profile is decreasing.
It attains \(\sigma\) at \((x,y)\) by \eqref{eq:limitF}. Differentiating
in the first variable gives
\[
  \nabla_x G(x,y)=(r-r^{-1})e,
\]
where \(e\) is the initial unit tangent of the chosen geodesic.
Since \(r<1\), this determines \(e\). All the minimizers lie in the
smooth flat open set \(\bigcup_i U_i\), where the geodesic equation
has unique solutions for given initial data. Thus \eqref{eq:opposites}
also gives the disjoint union
\begin{equation}\label{eq:graphs}
  \mathcal C\cap\{0<d<1\}=\bigsqcup_{i=1}^N\Gamma_i,
  \qquad
  \Gamma_i=\{(x,\tau_i(x)):x\in U_i\setminus\{m_i\}\}.
\end{equation}

Let \(\mathcal O_i\) consist of all pairs with \(0<d(x,y)<1\) for
which every minimizer lies in \(U_i\). This set is open. Indeed, if
minimizers for a converging sequence of pairs meet the closed complement
of \(U_i\), a uniformly convergent subsequence of their constant-speed
parametrizations gives a minimizer for the limit pair meeting that
complement. On \(\mathcal O_i\) the distance is the Euclidean chord
length. Put \(\mathcal O=\bigcup_i\mathcal O_i\). In the common flat
coordinates of the two endpoints define
\[
  \mathcal L\phi
  =\sum_{\ell=1}^2(\partial_{x_\ell}-\partial_{y_\ell})^2\phi.
\]
On an overlap the connecting segment lies in a single component of
the intersection of the disks. The change of coordinates on that
component is a Euclidean isometry, so the operators agree.
Using \eqref{eq:greenlimit}, the cancellation of the mixed derivatives
of \(G\), and \(A=\pi/2\), we obtain
\begin{equation}\label{eq:flatoperator}
  \mathcal L F=8-\frac{4\pi}{A}=0,\qquad
  \mathcal L(\psi(s))=16\bigl(\psi'(s)+s\psi''(s)\bigr),
  \qquad s=d(x,y)^2.
\end{equation}

\subsection{A probability measure and its marginals}
We next perturb in three ways. A potential in the first coordinate
controls its marginal, a function of squared distance controls the
distribution of that distance, and a local test on \(\mathcal O\)
will give harmonicity along the graphs.

\begin{lemma}\label{lem:balance}
There is a probability measure \(\nu\) on \(\mathcal C\) whose first
marginal is \(\alpha/A\) and whose pushforward by \(s=d^2\) is Lebesgue
measure on \([0,1]\). Moreover,
\begin{equation}\label{eq:balance}
  \int_{\mathcal C}\mathcal L\phi\,\dd\nu=0
  \qquad\text{for all }\phi\in C_c^\infty(\mathcal O),
\end{equation}
where \(\phi\) and \(\mathcal L\phi\) are extended by zero.
\end{lemma}

\begin{proof}
For \(k\in C^\infty(S)\) set
\[
  \bar k_j=A_j^{-1}\int_S k\,\dd\alpha_j,\qquad
  \bar k=A^{-1}\int_S k\,\dd\alpha.
\]
Solve \(\Delta_{g_j}w_j=k-\bar k_j\) with zero round mean.
By \eqref{eq:densities} the right sides of
\(\Delta_0w_j=\rho_j^2(k-\bar k_j)\) converge in \(L^p\) for some
\(p>1\). Elliptic estimates and Sobolev embedding give uniform
convergence of \(w_j\) to a function \(w\), smooth on the flat disks
and satisfying \(\Delta_g w=k-\bar k\) there.

Take a real polynomial \(\psi\) with \(\psi'(1)=0\) and
\(\phi\in C_c^\infty(\mathcal O)\). We claim that the continuous function
\[
  Q(x,y)=k(x)-\bar k+16\bigl(\psi'(s)+s\psi''(s)\bigr)
                +\mathcal L\phi(x,y)
\]
has \(\min_{\mathcal C}Q\leq0\). For small fixed \(t>0\) maximize
\begin{equation}\label{eq:perturbed}
  F_j(x,y)+t\bigl(w_j(x)+\psi(s_j)+\phi(x,y)\bigr),
  \qquad s_j=d_j(x,y)^2.
\end{equation}
The perturbations in parentheses are uniformly bounded, so a maximizing
pair \(z_{j,t}\) exists off the diagonal. The derivative of the total
radial profile with respect to \(s_j\) is
\(\tfrac12(1-a_j/s_j)+t\psi'(s_j)\). For all sufficiently small \(t\)
it is negative on \((0,1]\) for every \(j\), since
\(a_j>1\) and \(|\psi'(s_j)|\leq\|\psi''\|_{L^\infty[0,1]}(1-s_j)\).
For each \(j\) the strict sign persists on a neighborhood of \(1\),
as required for the energy comparison at a diameter pair.

Pass to a subsequence with \(z_{j,t}\to z_t\).
If the maximizing pairs lie outside \(\supp\phi\) along a subsequence,
apply \eqref{eq:radial} to the full radial profile, with \(v=s_j/2\).
The maximum inequality at those pairs gives
\[
  0\geq 8-\frac{4\pi b_j}{A_j}
    +t\bigl[k(x)-\bar k_j+16\bigl(\psi'(s_j)+s_j\psi''(s_j)\bigr)\bigr].
\]
The first two terms sum to \(o(1)\). Since \(\mathcal L\phi\) vanishes
at these pairs, continuity yields \(Q(z_t)\leq0\).

Otherwise \(z_t\in\supp\phi\subset\mathcal O\). Near \(z_t\) the
functions in \eqref{eq:perturbed} converge locally uniformly to the
smooth function \(F+t(w(x)+\psi(s)+\phi)\). It has a local maximum at
\(z_t\), so applying \(\mathcal L\) and using \eqref{eq:flatoperator}
gives \(0\geq tQ(z_t)\).

For a constant \(C\) independent of \(j,t\), comparison with a maximizer
of \(F_j\) gives \(0\leq\sigma_j-F_j(z_{j,t})\leq Ct\).
Take \(t_n\downarrow0\) with \(z_{t_n}\to z_*\) and choose strictly
increasing \(j_n\) so that \(z_{j_n,t_n}\) is within \(1/n\) of
\(z_{t_n}\) in the round product metric. By \eqref{eq:near},
\(z_*\in\mathcal C\), and \(Q(z_*)\leq0\).

The restrictions of all such \(Q\) form a real linear subspace of
\(C(\mathcal C)\) disjoint from the open cone of strictly positive
functions. Hahn--Banach separation gives a nonzero positive linear
functional annihilating this subspace. Normalizing its value on \(1\)
and using the Riesz representation theorem gives a probability measure
\(\nu\). Varying \(k\) and \(\phi\) separately gives the first marginal
and \eqref{eq:balance}. Varying \(\psi\) gives
\(\int_{\mathcal C}(s\psi'(s))'\,\dd\nu=0\).
For any polynomial \(f\) with \(\int_0^1 f(u)\,\dd u=0\), choose
\[
  \psi'(s)=\int_0^1 f(su)\,\dd u.
\]
Then \(\psi'(1)=0\) and \((s\psi'(s))'=f(s)\).
Density of polynomials in \(C([0,1])\) proves the assertion about
the pushforward of \(\nu\).
\end{proof}

\section{The two complementary disks}\label{sec:cover}

By Lemma~\ref{lem:balance} the sets \(d=0\) and \(d=1\) are
\(\nu\)-null. Let \(\nu_i\) be the first marginal of
\(\nu|_{\Gamma_i}\). By \eqref{eq:graphs},
\begin{equation}\label{eq:decomp}
  \sum_i\nu_i=\frac{\alpha}{A}.
\end{equation}
We show that each \(\nu_i\) has a harmonic density on its disk.

For \(\beta\in C_c^\infty(U_i\setminus\{m_i\})\), the part of
\(\Gamma_i\) above \(\supp\beta\) is compact in \(\mathcal O_i\) and
disjoint from all \(\overline{\Gamma_k}\) with \(k\ne i\). Indeed,
the only points added in closing any graph have \(d=0\) or \(d=1\)
by \eqref{eq:opposites} and the closed disk extension. Multiply
\(\beta(x)\), extended by zero, by a smooth cutoff equal to one near
that compact part and supported in
\(\mathcal O_i\setminus\bigcup_{k\ne i}\overline{\Gamma_k}\). The
resulting \(\phi\) restricts to \(\beta\) on \(\Gamma_i\). In centered
flat coordinates \(\tau_i(x)=-x\), so
\[
  \mathcal L\phi(x,-x)=\Delta_x\bigl(\phi(x,-x)\bigr)=\Delta\beta(x).
\]
Thus \eqref{eq:balance} implies \(\int\Delta\beta\,\dd\nu_i=0\).
Weyl's lemma gives \(\dd\nu_i=h_i\,\dd\alpha\) on the punctured disk,
where \(h_i\) is harmonic. By \eqref{eq:decomp},
\(0\leq h_i\leq 1/A\), so the singularity at the center is removable.
There is no atom there. Retain only the indices for which
\(h_i\not\equiv0\). The strong minimum principle gives \(h_i>0\) on
each retained disk, and
\begin{equation}\label{eq:hcover}
  \sum_{i:\,x\in U_i}h_i(x)=\frac1A
  \qquad\text{for \(\alpha\)-almost every }x\in S.
\end{equation}

We claim that \(\partial U_i\cap U_j=\varnothing\) for distinct
retained indices. Suppose a boundary point of \(U_i\) lies in \(U_j\).
In a flat chart there, the boundary is locally a circular arc of radius
\(1/2\), with \(U_i\) on the side toward the center of the circle.
Indeed, by continuity of the closed disk embedding, a sufficiently
small circular cap at the preimage of the point maps into the chart.
On the connected interior of the cap the coordinate map is a Euclidean
rigid motion, which extends to the arc by continuity. The embedding
excludes any other part of the boundary after the chart is shrunk.

The same description holds for every retained boundary through this
point. Two of these arcs cannot coincide on a subarc. Their inward
unit normals would agree, and the two radial geodesics of length \(1/2\)
along the common normal would have the same initial data. Both lie in
the smooth union of the disks, so their centers would coincide. Since
there are only finitely many disks, we can therefore choose a point
on the arc of \(\partial U_i\) in \(U_j\) avoiding every other retained
boundary. In a small connected flat neighborhood \(V\) of this point
each other retained disk either contains \(V\) or misses it.

The sum of the densities of the other disks containing \(V\) is
harmonic on \(V\). By \eqref{eq:hcover} and continuity it equals \(1/A\)
on the nonempty open set \(V\setminus\overline U_i\). Unique continuation
gives the same equality throughout \(V\), forcing \(h_i=0\) on
\(V\cap U_i\), a contradiction.

It follows by connectedness that any two retained disks that intersect
must contain each other. Equal disks have the same center, since a
Euclidean isometry between the two open coordinate disks preserves the
center. Hence the retained disks are pairwise disjoint. They cover
\(S\) up to an \(\alpha\)-null set by \eqref{eq:hcover}. Each has area
\(\pi/4\), while \(\alpha(S)=\pi/2\), so exactly two remain. Denote
them by \(U_+,U_-\), with centers \(m_+,m_-\). Every nonempty open set
has positive \(\alpha\)-measure, so the two closures cover \(S\).
Each boundary point of an embedded closed disk is approached from its
exterior by the Jordan curve theorem. It therefore belongs to the
closure of the other disk and cannot lie in its interior. We conclude
that
\begin{equation}\label{eq:seam}
  S=\overline U_+\cup\overline U_-,
  \qquad U_+\cap U_-=\varnothing,\qquad
  \partial U_+=\partial U_-=\Sigma.
\end{equation}

\section{The boundary identification and strictness}\label{sec:strict}

\subsection{Matching the two boundary arclengths}
The two closed disk embeddings in \eqref{eq:seam} give a homeomorphism
between their boundary circles. To compare chords on the two sides,
we first show that this homeomorphism preserves arclength.

The centers are at distance one. Otherwise a midpoint between them
would belong to both open disks. Every \(x\in\Sigma\) has distance
\(1/2\) from each center. From \(m_+\) follow any radius to the seam
and then the corresponding radius to \(m_-\). The path has length one
and hence minimizes. Such paths cover both disks, so
\begin{equation}\label{eq:radialsum}
 d(m_+,x)+d(m_-,x)=1\qquad(x\in S).
\end{equation}

Let \(\ell_\pm\) be the pushforwards to \(\Sigma\) of Euclidean
arclength on the two boundary circles. Write \(s=d(m_+,\cdot)\).
By \eqref{eq:radialsum}, in the two disk coordinates \(s^2\) is given,
respectively, by the radial functions
\[
 f_+(r)=r^2,\qquad f_-(r)=(1-r)^2,\qquad 0\leq r\leq1/2 .
\]
We claim that
\begin{equation}\label{eq:flux}
 (\D s^2)|_\Sigma=\ell_- -\ell_+ .
\end{equation}
Indeed \(s^2\in W^{1,2}(S)\) by Lemma~\ref{lem:local}, and
\(\omega(\Sigma)=0\) since \(\alpha(\Sigma)=0\) and \(\rho\geq c>0\).
For \(\varphi\in C^\infty(S)\) write
\(\varphi_\pm=\varphi\circ\iota_{m_\pm}\). Conformal invariance of
the Dirichlet integral gives
\[
 \langle\D s^2,\varphi\rangle
 =-\int_S\langle\nabla_0 s^2,\nabla_0\varphi\rangle\,\dd\omega
 =-\sum_{\pm}\int_{|z|<1/2}
             \nabla f_\pm\cdot\nabla\varphi_\pm\,\dd x\,\dd y ,
 \qquad z=x+iy .
\]
Integrate by parts first on \(\delta<|z|<R<1/2\).
The inner flux tends to zero as \(\delta\downarrow0\), since both
radial derivatives are bounded. The interior Laplacians \(4\) and
\(4-2/r\) are integrable. As \(R\uparrow1/2\), the functions
\(\varphi_\pm\) converge uniformly along radii to their continuous
boundary values, and \(f_+'(R)\to1\), \(f_-'(R)\to-1\).
Thus the two outer boundary terms are
\(-\int\varphi\,\dd\ell_+\) and \(+\int\varphi\,\dd\ell_-\).
The interior terms charge only the open disks. This proves
\eqref{eq:flux} without any regularity assumption on the seam in the
round coordinates.

By \eqref{eq:distance}, \(\D s^2\leq4\,\dd\alpha\), so
\(\ell_-\leq\ell_+\). Both measures have total mass \(\pi\), hence they
are equal. In particular the boundary homeomorphism preserves the
length of each arc and therefore also the Euclidean length of every
chord.

\subsection{Extreme points of the convex body}
We return to the embeddings \(X_j\) and \(X\) of Section~\ref{sec:limit}.
Neither \(X(U_+)\) nor \(X(U_-)\) contains an extreme point of \(C\).
To see this, suppose \(p=X(x_0)\) is extreme with \(x_0\in U_+\),
and choose an open neighborhood \(V\) of \(x_0\) with
\(\overline V\subset U_+\). Then
\[
 p\notin\conv X(S\setminus V),
\]
since an extreme point cannot be a convex combination of other points
of \(C\). The convex hull on the right is compact. Strict separation
and continuity give an open spherical cap \(W\) and a number
\(\delta>0\) such that
\[
 \langle p,n\rangle\geq
 \max_{x\in S\setminus V}\langle X(x),n\rangle+\delta
 \qquad(n\in W).
\]
Uniform convergence of \(X_j\) implies that, for all large \(j\), every
support point of \(C_j\) with outer normal in \(W\) lies in \(X_j(V)\).
The Gauss map of \(M_j\) is a diffeomorphism with area Jacobian \(K_j\).
Consequently \(\kappa_j(\overline V)\geq\omega(W)>0\), and weak
convergence on the closed set gives
\[
 \kappa(\overline V)\geq\limsup_j\kappa_j(\overline V)\geq\omega(W)>0.
\]
This contradicts Lemma~\ref{lem:disk}. The other disk is handled in
the same way.

\subsection{A straight chord}
We show that a nontrivial Euclidean segment \([a,b]\) exists with
\begin{equation}\label{eq:chord}
 a,b\in X(\Sigma),\qquad (a,b)\subset X(U_+).
\end{equation}
Take \(p\in X(U_+)\) and a supporting plane \(H\) through \(p\).
The exposed face \(B=C\cap H\) has positive dimension since \(p\)
is not extreme. All extreme points of \(B\) are extreme in \(C\).
If \(B\) is a segment, both endpoints lie outside \(X(U_+)\).

Suppose \(B\) is two-dimensional. If its relative boundary meets
\(X(U_+)\), take a point of intersection. It is not extreme in \(B\),
so a supporting line of \(B\) there cuts out a segment containing
the point in its relative interior. The endpoints are extreme in
\(B\) and hence outside \(X(U_+)\). If the relative boundary misses
\(X(U_+)\), any chord of \(B\) through \(p\) has both endpoints
outside \(X(U_+)\). In all cases, take the closure of a component
of the part of the resulting segment in \(X(U_+)\). Its endpoints
are on the boundary of this open disk, proving \eqref{eq:chord}.

Every subsegment of \([a,b]\) minimizes intrinsic distance because
Euclidean distance is a lower bound for length. In the flat coordinates
of \(U_+\) its interior is locally straight, hence it gives a single
chord of length \(|a-b|\), with endpoints determined by the closed
disk embedding. The corresponding chord in \(U_-\) has the same length
by the arclength identification. Under \(X\circ\iota_{m_-}\) this
second chord becomes a space curve from \(a\) to \(b\) of length at
most \(|a-b|\), since the closed disk map is \(1\)-Lipschitz for
intrinsic distance. Equality in the Euclidean length bound forces the
image to be exactly \([a,b]\). Its interior would lie in both
\(X(U_+)\) and \(X(U_-)\), contrary to \eqref{eq:seam}.

This contradiction rules out \eqref{eq:equality} for every convex
body with nonempty interior in \(\R^3\). We have proved
\[
 A(\partial C)<\frac{\pi}{2}D(\partial C)^2.
\]

\section{Planar doubles and optimality}\label{sec:sharp}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let \(M\) be the double of a planar convex body \(\Omega\). Its area
is \(2|\Omega|\). The projection onto \(\Omega\) is a \(1\)-Lipschitz
surjection, so \(D\geq\diam\Omega\). Points in one copy can be joined
by a straight segment. For points in different copies, take a line
through their projections \(x,y\), choosing any such line if \(x=y\).
Its intersection with \(\Omega\) is a segment \([u,v]\). The paths
changing copies at \(u\) and \(v\) have lengths whose sum is
\[
 (|x-u|+|y-u|)+(|x-v|+|y-v|)=2|u-v|.
\]
The shorter has length at most \(\diam\Omega\), hence
\(D=\diam\Omega\).

The Brunn--Minkowski inequality and the inclusion
\(\Omega-\Omega\subseteq\overline B(0,D)\) give
\[
 4|\Omega|\leq|\Omega-\Omega|\leq\pi D^2.
\]
This proves \eqref{eq:main}. If equality holds, the equality criterion
in Brunn--Minkowski \cite[Theorem~7.1.1]{Schneider} implies that
\(\Omega\) and \(-\Omega\) are homothetic. Their equal areas make them
translates, so after translation \(\Omega=-\Omega\). Thus
\(2\Omega=\Omega-\Omega=\overline B(0,D)\), where the last equality
uses the fact that a proper compact convex subset of the disk has
smaller area. Conversely the double of a disk of radius \(R\) has
area \(2\pi R^2\) and diameter \(2R\).

Finally consider the smooth strictly convex ellipsoids
\[
 M_t=\{(x,y,z)\in\R^3:x^2+y^2+z^2/t^2=1\},\qquad 0<t\leq1 .
\]
The two closed halves cut out by \(z=0\) each project orthogonally
onto the unit disk, so \(A(M_t)\geq2\pi\). Any two distinct points of
\(M_t\) lie in a common vertical plane. At distance \(h<1\) from the
vertical axis its section has semiaxes \(s=\sqrt{1-h^2}\) and \(ts\).
The perimeter of this ellipse satisfies
\[
 s\int_0^{2\pi}\!\sqrt{\sin^2\theta+t^2\cos^2\theta}\,\dd\theta
 \leq s\int_0^{2\pi}\!(|\sin\theta|+t|\cos\theta|)\,\dd\theta
 =4s(1+t).
\]
Taking the shorter arc gives \(D(M_t)\leq2(1+t)\). Hence
\[
 \frac{\pi}{2(1+t)^2}\leq\frac{A(M_t)}{D(M_t)^2}<\frac{\pi}{2}.
\]
Letting \(t\downarrow0\) proves optimality in the smooth strictly
convex class.
\end{proof}

\end{document}